\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\papertitle}{The sharp quartic centering gap and extremal profiles of symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{18 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For origin-symmetric planar decagons at linear Banach--Mazur distance
excess \(h\) from an affine-regular hexagon, we determine the next term
of the maximal centering gap of the vertex index. Conditional on the
specified predecessor results, the supremum is
\(h^2/4+((36+35\sqrt2)/48)h^3+d_*h^4+o(h^4)\), where
\(d_*=-(35428+26557\sqrt2)/3456\). We classify the sequences attaining
this coefficient by six rescaled shape parameters and a sharp
one-sided condition at the finite centered orientation switch.
An analytic attaining family has exact distance excess \(h\); its
optimal sandwich map is unique up to hexagon symmetry, independently
of the vertex-index premises. The unrestricted minimum occurs at a
simultaneous cap and gauge switch, rather than at the relaxed stationary radius.
\end{abstract}
\PaperAssuranceStatus{The results are provisional. ChatGPT and Claude provided AI
reviews of the proof note and preceding manuscript; exact algebra and
finite geometry checks passed. The index conclusions depend on earlier
provisional results about actual enclosing polygons. The witness's
metric theorem has an internal geometric proof. Neither these
arguments nor their dependencies have received documented qualified
human examination or formal proof verification; further verification
is needed before the claims can be treated as established.}

\section{The quartic envelope}\label{sec:intro}
For an origin-symmetric planar convex body \(K\) with interior, let
\(N_K(p)=\inf\{t>0:p\in tK\}\). The vertex index \(V(K)\) is the infimum
of \(\sum_iN_K(p_i)\) over finite enclosures
\(K\subset\conv\{p_i\}\) \cite{bl}. Its centered restriction \(W(K)\)
uses origin-centered parallelograms. Costs always sum the gauges of
the \emph{actual vertices}. Put
\[
 H=\{(x,y):|x|,|y|,|y-x|\le1\},\qquad
 \delta(K)=\inf_{L\in\mathrm{GL}(2,\R)}
       \{\rho-1:H\subset LK\subset\rho H,\ \rho\ge1\}.
\]
There are no translations in this convention. Both indices and this
distance are invariant under invertible linear changes of \(K\).
Throughout, a genuine symmetric decagon has ten distinct extreme vertices.
Define the distance-level supremum
\[
 M_{10}(h)=\sup\{W(K)-V(K):K\text{ is a genuine symmetric decagon},\
                                      \delta(K)=h\}.
\]
The preceding sharp cubic bound \cite{sc} and cubic-extremizer
classification \cite{ce} identify the first two terms and the limiting
shape. Here we determine how that shape must move at the next scale.
Set
\begin{equation}\label{eq:coeff}
 c_*={36+35\sqrt2\over48},\qquad
 d_*=-{35428+26557\sqrt2\over3456}=-21.1184229097\ldots.
\end{equation}

\begin{theorem}\label{thm:envelope}
Assume the predecessor premises in \S\ref{sec:imports}. Then
\[
 M_{10}(h)=h^2/4+c_*h^3+d_*h^4+o(h^4)\qquad(h\downarrow0).
\]
In particular, for each \(\nu>0\) there is \(h_\nu>0\)
such that every genuine symmetric decagon with
\(0<h=\delta(K)<h_\nu\) satisfies
\[
 W(K)-V(K)\le h^2/4+c_*h^3+(d_*+\nu)h^4.
\]
There is an analytic family attaining
\(h^2/4+c_*h^3+d_*h^4+O(h^5)\) for every sufficiently small positive \(h\).
\end{theorem}

The upper remainder is uniform \(o(h^4)\), not a universal \(O(h^5)\).
The theorem does not allow that remainder to be deleted. It also does
not assert a numerical cutoff or uniqueness of a finite-distance extremal body.

\paragraph{Strategy and the two cruxes.}
Earlier stability forces any potentially improving sequence into
true-distance charts whose six shape deviations are \(O(h)\).
The first new crux is to use an \emph{actual optimal sandwich map} to
extract a third-order contact cone and an additional short-side
inequality. The second is to keep the unrestricted radius free while
minimizing through the cap and gauge switches. A positive-loss identity
then solves the entire limiting problem, including all ties. Equality
selects one rescaled profile. Three analytic equations realize it while
making the split vertex map exactly to \(-e_1\), with the split
amplitude moving inward as \(g=1-mh+O(h^2)\).

\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}X@{}}
\toprule
Conclusion & Logical ingredients\\\midrule
Uniform upper bound & Predecessor extraction; true-metric constraints;
uniform clipped minimum; positive-loss identity.\\
Exact witness metric & Analytic witness, complete geometry signs,
six exact contacts and a compactness argument; no index premises.\\
Actual index attainment & Witness metric plus the predecessor lower
comparisons for every actual local enclosure and global localization.\\
Shape classification & The upper argument's equality conditions and
the exact finite centered switch, in both directions.\\\bottomrule
\end{tabularx}

\section{Predecessor premises and exact charts}\label{sec:imports}
We abbreviate the cubic-extremizer source \cite{ce} as CE and the
sharp-cubic source \cite{sc} as SC. The index assertions are
conditional on the following named inputs.
They are results of the author's own provisional, unrefereed preprints.
Their complete earlier proofs are not re-established here.
\begin{description}
\item[H1.] The hexagon value \(V(H)=W(H)=3+2\sqrt2\),
the five-vertex lower bound six, and the triangle/cardinality facts in
\cite[Theorem 1.1, \S5 and the proof of Lemma 2.2]{hex}.
This value conflicts with the hexagon equality \(V(H)=6\) asserted
by Bezdek--Litvak \cite[abstract, p.~1, and Remark~2 after
Theorem~4.1, p.~8, arXiv v1]{bl}; it is not used here as an
uncontested standard fact.
The elementary enclosure with opposite pairs
\(\pm(12/7,6/7),\pm(0,6/5)\) from the H1 source gives
\(V(H)\le W(H)\le204/35<6\); this checks the disagreement but
does not prove the imported lower bound.
\item[H2.] The complete hexagon minimizer
classification in \cite[Lemma 3.1]{oct}, including noncentered endpoints
and symmetry copies, is needed for localization of arbitrary enclosures.
\item[P1.] The uniform bound
\(W-V\le h^2/4+c_*h^3+C_{\rm bd}h^4\) and true-distance chart extraction in
\cite[Theorem 1.1, \S\S2--3]{sc}; together with the full-tail argument
and quantitative rate estimate in \cite[Theorem 1.1, Lemma 6.1 and its proof]{ce}.
The latter applies on a fixed small saturation box for every fixed
finite \(L\), with \(g\ge1-Lh\).
\item[P2.] The actual diagonal lower
comparison and matching clipped construction in \cite[\S4]{sc},
and the centered and competing local values and global orientation
selection in \cite[\S\S3--5]{ce}. The comparisons concern \emph{every
nearby actual enclosing quadrilateral}, before minimization. They have
positive transverse allowances and common collars, cover all positive
raw radii there, and hold on the same box with \(g\ge1-Lh\), including
\(g<1\). They give the exact formulas in
\eqref{eq:global} below. The lower comparisons and product property reuse
\cite[\S3.2, (11)--(12), and Proposition 4.1]{nl},
\cite[\S\S3--6]{orientation}, \cite[\S\S4.3,5.2]{coupled}
and \cite[\S5]{contactshift}
at the precise scopes recorded in the support's source map.
\end{description}
In particular, trial-polygon feasibility alone cannot replace P2.
The new witness has \(g=1-mh+O(h^2)<1\); the explicit inward range
in P1--P2 is indispensable. The new quartic coefficient and its
metric constraints are not imported premises.

Write
\begin{equation}\label{eq:constants}
\begin{gathered}
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad s_0=2-r,\quad
 \tau=r-1=1/T,\quad B=T/2,\quad\beta_*=r/3,\\
 a_*=(9+8r)/4+G\beta_*/2,\qquad
 b_*=33/4-5r+s_0\beta_*/2,\\
 \Lambda_W=(910+709r)/432,\qquad m=1+G\beta_*=(5+2r)/3.
\end{gathered}
\end{equation}
An admissible chart represents, after a linear change, the half-cycle
\(e_1,v,e_2,z,w\), followed by its negatives, as
\begin{equation}\label{eq:chart}
\begin{gathered}
 \Gamma=G-ah,\quad U=1-gh,\quad J=\Gamma gh,\quad w=(-U,J),\\
 \sigma=s_0+(b+s_0-\tau\beta)h,\quad
 U_y=1+\beta h-\beta h^2/\sigma,\quad
 d={\Gamma hU_y\over1+\Gamma\beta h},\\
 M=\begin{pmatrix}1+h&\beta h\\d&U_y\end{pmatrix},\qquad
 v=(A,D)=M^{-1}\binom{1-h^2/(1-d)+\eta h^2}{1+h},\\
 z=(z_x,z_y)=M^{-1}\binom{-\sigma}{1+h-\sigma}
                                  +\binom0{\zeta h^2}.
\end{gathered}
\end{equation}
Admissibility requires genuine ordered vertices and the \emph{actual}
scale \(h=\delta(K)\). The nominal map \(M\) need not itself be an
optimal or feasible sandwich for a general admissible chart.
Fix a sufficiently small \(\omega>0\) and write
\[
 \mathcal U_\omega=\{\max(|g-1|,|\beta-\beta_*|,|a-a_*|,
                   |b-b_*|,|\eta|,|\zeta|)<\omega\}.
\]
We choose this fixed chart box inside the neighborhoods of CE
and SC where P1--P2 apply. For each fixed finite \(L\), their
true-distance domain also requires \(g\ge1-Lh\).
The radial collar around \(Z=T\) is chosen separately.

\subsection{The exact local minima}\label{sec:locals}
The upper star is the intersection of the lines through \(e_2,Sv\)
and through \(-e_1,-Qv\). Solving the two incidence equations gives
\begin{equation}\label{eq:star}
 p(Q,S)=\left({AS((A-D)Q-1)\over AQ+DS-1},
             {DQ(1+(A-D)S)\over AQ+DS-1}\right).
\end{equation}
With \(\theta=(z_y-1)/z_x\), define the selected gauge sum
\begin{equation}\label{eq:F}
 F(Z,Q)=Z-\theta\{p_x(Q,Z-Q)+p_x(Z-Q,Q)\}
             +p_y(Q,Z-Q)+p_y(Z-Q,Q).
\end{equation}
Let \(E_{\rm rel}=\min_ZF(Z,1)\) and let \(Z_e\) be its stationary
radius near \(T\). The diagonal unrestricted minimum from P2 is
\begin{equation}\label{eq:clamp}
 V_d=\min_Z F(Z,Q^\sharp(Z)),\qquad
 Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\},\quad
 C_h={\Gamma\over\Gamma A-D}.
\end{equation}
Here \(Q_g\) is the analytic root near one of
\begin{equation}\label{eq:gauge}
 kQ[1+(A-D)(Z-Q)]=z_yAZ,\qquad k=z_yA-z_xD.
\end{equation}
Indeed, evaluating \((z_y,-z_x)\) at \eqref{eq:star} and clearing its
positive denominator gives \eqref{eq:gauge}. At the limiting point
\(\partial_Q\) of its left-minus-right side is one. The cap is a
containment constraint; the gauge root makes the selected gauge valid.
Both must be retained simultaneously.

The two centered scalar values are independently optimized. Put
\(\mathcal J(P,R,c,u)=(\sqrt{Pu}+\sqrt R)^2/c\) and set
\begin{equation}\label{eq:centered}
\begin{gathered}
 c_d=(A+D)/2,\quad x_d={(A-D)(D-\theta A)\over2c_d},\\
 W_d=\mathcal J(1+x_d,D+\theta A+x_d,c_d,1),\\
 u=A/U,\quad v_\circ=D+Ju,\quad k_\circ=v_\circ-1,\\
 C=\mathcal J\left(1-{k_\circ^2\over u(v_\circ+1)},
 {4v_\circ\over v_\circ+1},{v_\circ+1\over2},u\right).
\end{gathered}
\end{equation}
All denominators and radical arguments stay in their regular positive
ranges on one fixed neighborhood. P2 gives
\begin{equation}\label{eq:global}
 V=\min(V_d,C),\qquad W=\min(W_d,C).
\end{equation}
The competing orientation is exactly centered: its unrestricted and
centered values are both \(C\). The third orientation and triangles,
and genuine enclosures with at least five vertices, are excluded by
the stated localization inputs. In particular a positive gap implies
\(V=V_d\). There is a unique analytic centered switch \(\beta_c\)
near \(\beta_*\), with the other chart parameters held fixed, such that
\begin{equation}\label{eq:switch}
 C-W_d=(3B+O(h))h(\beta_c-\beta).
\end{equation}
This exact sign relation will matter one order beyond the shape limits.

\section{True-distance constraints at the quartic scale}\label{sec:cone}
\begin{lemma}[Bounded rescaled charts]\label{lem:charts}
Under P1, any sequence with
\(W-V=h^2/4+c_*h^3+O(h^4)\) has admissible charts on a full tail with
\begin{equation}\label{eq:controls}
 \gamma={g-1\over h},\quad \mu={\beta-\beta_*\over h},\quad
 \alpha={a-a_*\over h},\quad\chi={b-b_*\over h},\quad
 \epsilon={\eta\over h},\quad\xi={\zeta\over h}
\end{equation}
bounded, and \((\beta-\beta_c)_+=O(h^3)\).
The bounds may depend on the sequence, but not on its index.
\end{lemma}
\begin{proof}
The prior common upper bound and the assumed lower bound give the
two-sided quartic closeness required by \cite[Lemma 6.1]{ce}.
First, quartic closeness implies cubic attainment, so
\cite[Theorem 1.1]{ce} puts the full tail of the selected charts
inside the fixed chart box \(\mathcal U_\omega\) just defined.
This is the box on which its Lemma 6.1 and global formula (7)
apply, for each fixed finite \(L\). Its deficit estimate then
gives all six \(O(h)\) deviations and the stated overshoot. The short-side extraction in \cite[\S\S2--3]{sc} supplies
\(g\ge1-Lh\) for a finite \(L\). To obtain a full tail rather than
merely a favorable subsequence, suppose no common chart bounds exist.
Choose successive terms with no admissible chart of bound \(j\).
The extraction and rate lemma give a bounded subsequence of these
terms, a contradiction. This is the full-tail selection argument of
\cite[proof of Theorem 1.1]{ce}. No differentiability of the chosen
parameters in \(h\) is required.
\end{proof}

\begin{lemma}[The contact cone and the actual short side]\label{lem:cone}
For any subsequential limit of the bounded controls in
\eqref{eq:controls},
\begin{equation}\label{eq:cone}
 \xi\le0,\qquad \xi-s_0\epsilon\le0,\qquad
 \gamma\ge-m,\qquad \mu\le-\Lambda_W-r\gamma/3.
\end{equation}
These are necessary constraints, not a sufficiency criterion for
realizing arbitrary formal controls.
\end{lemma}
\begin{proof}
\emph{First crux: compare with a true optimal map before taking jets.}
Write \(E_1=Me_1\), \(E_2=Me_2\), \(C_v=Mv\), \(J_z=Mz\).
The principal outer contacts are
\[
 (E_1)_x=1+h,\quad (C_v)_y=1+h,\quad
 (J_z)_y-(J_z)_x=1+h+\zeta h^2(U_y-\beta h).
\]
The line of the short inner side passes through \(e_1\) exactly.
The inner incidence at \((1,1)\) on the line \(E_1C_v\) has determinant
residual \((1-d)\eta h^2\). The incidence at \(e_2\) on \(E_2J_z\)
has slack \(\beta\zeta h^3/(\sigma+\beta h)\). These are finite
supporting-line tests; membership in the finite side is not assumed
for a possibly infeasible nominal \(M\). At the scale
\eqref{eq:controls} their residuals are respectively zero, zero,
\(\xi h^3+O(h^4)\), zero, \(\epsilon h^3+O(h^4)\), and \(O(h^4)\),
after the positive supporting-form normalizations in
\cite[\S3]{sc}. In particular the short-side normalization
must remove its exact factor of \(h\), as follows.

Put \(V_s=E_1+\Gamma E_2\) and \(E_w=-Mw=E_1-ghV_s\).
For any relative map \(R_\Delta=I+\Delta\), the directed
short-side determinant has the exact factorization
\begin{equation}\label{eq:shortnormal}
 {\det(R_\Delta E_1-R_\Delta E_w,e_1-R_\Delta E_w)\over gh}
   =\det(R_\Delta V_s,e_1-R_\Delta E_1).
\end{equation}
Thus divide by the positive \(gh\), comparable to \(h\),
\emph{before} normalizing by the map displacement. The expression
on the right has bounded analytic coefficients as \(h\to0\).
At the limiting chart, for
\(\Delta=\left(\begin{smallmatrix}x_m&y_m\\q_m&t_m\end{smallmatrix}\right)\),
it equals \(Gx_m-q_m+G(x_mt_m-y_mq_m)\). The quadratic
error is uniformly \(O(\|\Delta\|^2)\), with no division by \(h\).

By the compactness argument in \cite[\S6]{ce}, an actual optimal
map, after a fixed hexagon symmetry on a subsequence, is
\((I+\Delta_h)M\), where \(\Delta_h\to0\). If
\(\|\Delta_h\|/h^3\to\infty\), subtract the finite contact values
before dividing by \(\|\Delta_h\|\). Nonlinear errors are
\(o(\|\Delta_h\|)\). A unit limiting displacement
\(\left(\begin{smallmatrix}x_m&y_m\\q_m&t_m\end{smallmatrix}\right)\)
would satisfy
\begin{equation}\label{eq:homcone}
\begin{gathered}
 x_m\le0,\quad q_m+t_m\le0,\quad
 s_0(x_m-q_m)+\tau(t_m-y_m)\le0,\\
 q_m\le Gx_m,\quad x_m+y_m\ge0,\quad t_m-y_m\ge0.
\end{gathered}
\end{equation}
The first and fourth rows imply \(x_m-q_m\ge0\). Thus the third and
sixth give \(x_m=q_m\), \(t_m=y_m\). The first and fourth now force
\(x_m=q_m=0\); the other rows force \(y_m=t_m=0\), a contradiction.
It follows that \(\Delta_h=O(h^3)\).

At that scale allow an outer-factor coefficient \(c\) and use the
six nonnegative limiting slacks
\[
\begin{aligned}
 m_1&=c-x_m,&m_2&=c-q_m-t_m,\\
 m_3&=c-s_0(x_m-q_m)-\tau(t_m-y_m)-\xi,&m_4&=Gx_m-q_m,\\
 m_5&=x_m+y_m+\epsilon,&m_6&=t_m-y_m.
\end{aligned}
\]
Two positive dual combinations are
\begin{align*}
 m_3+s_0m_4+s_0Tm_1+\tau m_6&=Tc-\xi,\\
 m_3+s_0m_2+s_0m_5+(\tau+s_0)m_6&=(1+s_0)c+s_0\epsilon-\xi.
\end{align*}
At the true distance \(c=0\), giving the first two claims.

The six line tests omit a genuine side constraint. Directly from
\eqref{eq:chart},
\begin{equation}\label{eq:gmin}
 E_w=-Mw=E_1-gh(E_1+\Gamma E_2),\quad
 e_1=E_1-g_{\min}h(E_1+\Gamma E_2),\quad
 g_{\min}={1\over1+(1+\Gamma\beta)h}.
\end{equation}
The directed determinant of the side \(-J_z,E_w\), tested at \(e_1\),
is \((\gamma+m)h^2+O(h^3)\). The actual relative map correction
\(O(h^3)\) changes this test by only \(O(h^3)\). Containment forces
\(\gamma\ge-m\). This is why going below the short-side threshold
cannot be repaired by the nominal metric cone alone.

For the orientation constraint use CE \S4, equations (4)--(6)
\cite{ce}: its threshold expansion, contact sensitivities and
exact sign relation give
\[
 \beta_c=\frac{r(2-g)}3-h\Lambda(g,a,b,\eta,\zeta)+O(h^2),
 \qquad \Lambda=\Lambda_W+O(h)
\]
on bounded rescaled control sets. Inserting \(g=1+\gamma h\)
and \(\beta=\beta_*+\mu h\) therefore gives
\[
 \beta_c-\beta=-(\mu+\Lambda_W+r\gamma/3)h+O(h^2).
\]
Multiplication by the positive prefactor in \eqref{eq:switch}
yields the required expansion
\[
 C-W_d=-3B(\mu+\Lambda_W+r\gamma/3)h^2+o(h^2).
\]
The overshoot estimate of Lemma~\ref{lem:charts}, together with
\eqref{eq:switch}, gives \(C-W_d\ge-O(h^4)\). Dividing by
\(h^2\) makes the limiting coefficient nonnegative.
The switch identity alone would not supply this sign.
\end{proof}

\section{Uniform minimization through both switches}\label{sec:radius}
Set
\begin{equation}\label{eq:jetconstants}
\begin{gathered}
 z_1=13/12+5r/6,\quad K_1=(3+6r)/8,\quad k_0=(1+6r)/8,\\
 D_0=-571/48-2371r/192,\quad C_0=-329/36-10181r/1728,\\
 R_0=-10949/864+20749r/1728,\quad L_0=-3167/432-3131r/576,\\
 D_2(\mu)=D_0+K_1(\mu+\Lambda_W),\quad
 C_2(\mu)=C_0+(s_0/2)(\mu+\Lambda_W),\\
 R_2(\mu)=R_0+(r/2)(\mu+\Lambda_W),\quad
 L_2(\mu)=L_0+(G/2)(\mu+\Lambda_W).
\end{gathered}
\end{equation}
Expansion of \eqref{eq:star}--\eqref{eq:centered}, with their separate
scalar optimizations, yields, uniformly on bounded control sets,
\begin{equation}\label{eq:jets}
\begin{aligned}
 W_d-E_{\rm rel}
 &=h^2/4+c_*h^3+
 [D_2(\mu)-s_0\alpha/8-G\chi/8-s_0\epsilon/8+\xi/4]h^4+o(h^4),\\
 Z_e&=T+z_1h+L_2(\mu)h^2+o(h^2),\\
 {Z_e-C_h-1\over h^2}&=C_2(\mu)-\alpha/T^2+o(1),\\
 {Q_g(Z_e)-1\over h^2}&=R_2(\mu)-T\chi+o(1).
\end{aligned}
\end{equation}
For a direct coefficient derivation, insert \eqref{eq:chart} into
\eqref{eq:F}, solve successive coefficients of \(F_Z(Z_e,1)=0\),
and insert that solution into \eqref{eq:gauge}. At \(h=0\),
\[
 F_0(Z,Q)=Z+{2Z\over Z-1},\quad F_{ZZ}(T,1)=r,
 \qquad F_Q(Z_e,1)=Th^2+O(h^3).
\]
The first two coefficients of the last derivative vanish. These
identities also follow by differentiating the rational star before
substituting its chart jets. All six controls are retained together
in \eqref{eq:jets}; a calculation on a single trial path would not
establish the required uniform formula. Denominators stay away from
zero on a compact neighborhood, so the Taylor remainders are common
on each bounded control set. The exact coefficient identities and a
formal polynomial implementation are provided in the support.

\begin{lemma}[Uniform clipped-radius limit]\label{lem:radius}
For bounded controls, the localized minimizer in \eqref{eq:clamp}
satisfies \(Z-Z_e=O(h^2)\) and \(Q^\sharp(Z)-1=O(h^2)\), uniformly.
For any convergent control subsequence put \(Z=Z_e+xh^2\),
\(Q=1+qh^2\). The normalized extra cost converges, with its minimum,
to
\begin{equation}\label{eq:model}
 {r\over2}x^2+Tq,\qquad
 q\ge0,\quad A_r=q-C_2(\mu)-x+\alpha/T^2\ge0,\quad
 B_r=q-R_2(\mu)-\tau x+T\chi\ge0.
\end{equation}
The conclusion includes a simultaneous cap and gauge tie.
\end{lemma}
\begin{proof}
\emph{Second crux: bound the minimizing scale before passing to a limit.}
At \(Z_e\) the clamp raises \(Q\) by \(O(h^2)\). Since the
\(Q\)-derivative there is \(O(h^2)\), its value cost is \(O(h^4)\).
The relaxed objective has a common positive curvature.
The precise product property in P2 is the following. Write
\(\Pi=Q(Z-Q)\) and \(F(Z,Q)=\widehat F(Z,\Pi)\).
Direct simplification of the star formula gives
\[
 \widehat F=Z+\frac{\mathcal N_0+\mathcal N_1\Pi}
                         {\mathcal D_0+\mathcal D_1\Pi},
\]
where
\[
\begin{aligned}
 \mathcal N_0&=Z^2(\theta A^2+D^2)-Z(\theta A+D),\\
 \mathcal N_1&=(A+D)Z(A-D)(D-\theta A),\\
 \mathcal D_0&=ADZ^2-(A+D)Z+1,\qquad
 \mathcal D_1=(A-D)^2.
\end{aligned}
\]
Thus
\[
 \partial_\Pi\widehat F=
 \frac{\mathcal N_1\mathcal D_0-\mathcal N_0\mathcal D_1}
      {(\mathcal D_0+\mathcal D_1\Pi)^2}.
\]
The numerator is independent of \(\Pi\), and the denominator
tends to \((Z-1)^4>0\) on the collar. Positivity checked at
one product therefore holds over the full product interval.
On a fixed sufficiently short collar \(|Z-T|\le\rho\),
uniformly for the bounded controls and \(1\le Q\le Z/2\),
\[
 \partial_\Pi\widehat F=h^2k_2(Z)+O(h^3),\qquad k_2(T)=T^2>0.
\]
This is the product comparison of \cite[\S4, ``Repair and clipping''
and ``Uniform scalar expansions'']{sc},
\cite[\S\S4.3,5.2]{coupled}, and \cite[\S5]{contactshift}.
Shrink the collar once so that \(k_2\) is positive throughout.
Since \(\Pi\) increases from \(Z-1\) on that half-interval,
\(F(Z,Q)\ge F(Z,1)\). The relevant clamp is near \(Q=1\),
so it lies in this interval. Hence the actual clipped value is
no smaller than the relaxed value. Comparison with that
trial at \(Z_e\) therefore gives
\(\kappa|Z-Z_e|^2/2\le M_1h^4\), so \(Z-Z_e=O(h^2)\).
The cap and implicit root have common Lipschitz constants, giving
the second bound. Localization in P2 excludes radii outside the
fixed collar before this estimate is used.

On the resulting compact \(x\)-range, Taylor expansion at the
\emph{stationary} \(Z_e\) gives the quadratic term \(rx^2/2\) and
the independent penalty \(Tq\). The cap's limiting slope is one;
implicit differentiation of \eqref{eq:gauge} gives limiting slope
\(\tau\). These give all three inequalities in \eqref{eq:model}.
The maximum of finitely many functions is Lipschitz with respect
to the uniform norm. Thus its rescaled thresholds, and then the
normalized objectives, converge uniformly on the compact radius
set. Their minima converge as well. No differentiation of a moving
maximum at its tie is used. Oscillating controls are covered by
convergent subsequences of their bounded values.
\end{proof}

\section{The loss identity and the extremal profile}\label{sec:loss}
The quartic gap is bounded by the optimized objective
\begin{equation}\label{eq:Phi}
 \Phi=D_2(\mu)-s_0\alpha/8-G\chi/8-s_0\epsilon/8+\xi/4
                         -rx^2/2-Tq,
\end{equation}
subject to \eqref{eq:cone} and \eqref{eq:model}. The difference
between \(W_d\) and the actual centered value is a further
nonnegative loss. For fixed controls, \(x,q\) in this expression
are chosen to minimize the scalar cost in \eqref{eq:model}.

\begin{proposition}[Exact loss certificate]\label{prop:loss}
For all eight real variables in \eqref{eq:Phi}, the following is an
algebraic identity:
\begin{equation}\label{eq:loss}
\begin{aligned}
 d_*-\Phi={}&k_0(-\Lambda_W-r\gamma/3-\mu)
       +{k_0r\over3}(\gamma+m)\\
 &+{-\xi+(s_0\epsilon-\xi)\over8}
       +{3T\over4}q+{G\over8}A_r+{r\over8}B_r
       +{r\over2}\left(x+{1\over2r}\right)^2.
\end{aligned}
\end{equation}
Under the constraints every summand is nonnegative. Equality is
possible only at
\begin{equation}\label{eq:profile}
\begin{gathered}
 \gamma_*=-m=-{5+2r\over3},\qquad
 \mu_*=-\Lambda_W+rm/3=-{718+469r\over432},\\
 \alpha_*=-{22025\over432}-{20693r\over576},\qquad
 \chi_*={5411\over144}-{43367r\over1728},\qquad
 \epsilon_* =\xi_*=0,
\end{gathered}
\end{equation}
with scalar variables \(x_*=-1/(2r)\), \(q_*=0\).
\end{proposition}
\begin{proof}
Insert \eqref{eq:jetconstants} and expand the right side of
\eqref{eq:loss}. Using \(s_0T^2=G\), \(G/T=r\) and
\(G/T^2=s_0\) gives exactly the left side. The two metric terms
are separately nonnegative, so equality forces both \(\xi=0\)
and \(s_0\epsilon-\xi=0\). The first two terms fix \(\gamma,\mu\).
The square fixes \(x\), and \(q=A_r=B_r=0\) fixes \(q,\alpha,\chi\).
Solving these linear equations gives \eqref{eq:profile}.

Equivalently, maximize \(\Phi\) in \(\alpha,\chi\) at fixed
\(x,q\) by setting both residuals to zero. The coefficient of
\(q\) becomes \(-3T/4\), so \(q=0\); the remaining radius
dependence is a constant minus \(\bigl(x/2+rx^2/2\bigr)\). Its maximum is
at \(x_*\), not zero. Freezing the relaxed stationary radius
would therefore miss the sharp coefficient.
\end{proof}

\begin{proof}[Uniform upper bound in Theorem~\ref{thm:envelope}]
If it fails, choose a sequence exceeding the proposed bound by
\(\nu h^4\). P1's independent common fourth-order remainder
places that sequence within \(O(h^4)\) of the cubic expansion.
Lemma~\ref{lem:charts} gives bounded rescaled charts. Pass to a
subsequence of convergent controls and, by Lemma~\ref{lem:radius},
convergent rescaled minimizing radii. Lemma~\ref{lem:cone} supplies
the constraints. The limiting quartic gap is at most \(\Phi\),
since the centered orientation loss is nonnegative. But
Proposition~\ref{prop:loss} gives \(\Phi\le d_*\), a contradiction.
This sequential argument gives a uniform \(o(h^4)\) upper error.
It does not require a common chart bound for unrelated arbitrary
sequences, nor an effective small-\(h\) cutoff.
\end{proof}

\begin{theorem}[Quartic extremizers]\label{thm:class}
Under H1, H2, P1 and P2, a sequence of genuine symmetric decagons
with \(h\downarrow0\) satisfies
\[
 W-V=h^2/4+c_*h^3+d_*h^4+o(h^4)
\]
if and only if it admits admissible true-distance charts on a full
tail whose six controls in \eqref{eq:controls} converge to
\eqref{eq:profile} and
\begin{equation}\label{eq:overshoot}
 (\beta-\beta_c)_+=o(h^3).
\end{equation}
This is existence of a suitable chart selection, not a claim about
every arbitrary normalization or a unique body at finite \(h\).
\end{theorem}
\begin{proof}
Necessity first uses Lemma~\ref{lem:charts}. For a quartic-extremizing
sequence, \eqref{eq:loss} forces every nonnegative loss to tend to
zero on every convergent subsequence. The unique equality point
therefore fixes the full-tail limits of all six bounded controls.
The exact switch relation \eqref{eq:switch} gives
\begin{equation}\label{eq:orientationloss}
 {W_d-W\over h^4}=(3B+O(h)){(\beta-\beta_c)_+\over h^3}.
\end{equation}
Vanishing additional loss is exactly \eqref{eq:overshoot}.

Conversely, for the specified limits the limiting clamp is
\[
 q^\sharp(x)=\max\{0,x-x_*,\tau(x-x_*)\}.
\]
The cost \(rx^2/2+Tq^\sharp(x)\) has a unique minimum at \(x_*\):
its left derivative there is \(-1/2\) and its right derivative is
\(T-1/2>0\). Uniform scalar convergence gives the diagonal
quartic coefficient \(d_*\), and \eqref{eq:orientationloss} removes
only \(o(h^4)\). The diagonal gap is positive at leading order,
so the global formula \eqref{eq:global} gives the claimed actual gap.
This proof permits oscillating higher-order parameters and separate
admissible symmetry choices at each term.
\end{proof}

\section{An analytic attaining decagon}\label{sec:witness}
Put
\[
 z_{2,*}=L_2(\mu_*)+x_*=-2735/432-2827r/576,\qquad
 Z_*(h)=T+z_1h+z_{2,*}h^2.
\]
In \eqref{eq:chart} take \(\eta=\zeta=0\), set
\(g=g_{\min}\) as in \eqref{eq:gmin}, and solve
\begin{equation}\label{eq:IFT}
 R_1=Z_*-1-C_h=0,\qquad R_2=Q_g(Z_*)-1=0,\qquad R_3=C-W_d=0
\end{equation}
for \((a,b,\beta)\) near \((a_*,b_*,\beta_*)\).

\begin{lemma}[Analytic branch]\label{lem:IFT}
The system \eqref{eq:IFT} has a real-analytic branch for every
sufficiently small \(h\), with the first jets
\(g=1+\gamma_*h+O(h^2)\), \(a=a_*+\alpha_*h+O(h^2)\),
\(b=b_*+\chi_*h+O(h^2)\),
\(\beta=\beta_*+\mu_*h+O(h^2)\).
\end{lemma}
\begin{proof}
Each \(R_i\) vanishes at \(h=0\) for all nearby parameters.
Thus \(R_i/h\) has an analytic continuation. The positive
denominators and radical arguments in \S\ref{sec:locals} justify
this statement also for the implicit root \(Q_g\).
At \((a,b,\beta)=(a_*,b_*,\beta_*)\), the three extended
values \((R_i/h)|_{h=0}\) are zero, by the first-order cap,
gauge and centered-switch coefficients. Differentiation
at the base point, with the prescribed \(Z_*\) held fixed, gives
\begin{equation}\label{eq:Jac}
 D_{(a,b,\beta)}(R_1/h,R_2/h,R_3/h)=
 \begin{pmatrix}-T^{-2}&0&-r\\0&-T&0\\0&0&-3B\end{pmatrix},
 \qquad\det=-3/2.
\end{equation}
The implicit function theorem applies. Equating the next
coefficients gives exactly the jets displayed. In this calculation
\(g_{\min}\) depends on \(\beta\):
\(\partial_\beta g_{\min}=-\Gamma h+O(h^2)\).
It leaves the limiting Jacobian unchanged but must be retained
when calculating higher jets of the branch.
\end{proof}

\subsection{Complete geometry on a common interval}\label{sec:geometry}
The image half-cycle is \((E_1,C_v,E_2,J_z,-e_1)\). In fact
\eqref{eq:gmin} gives \(Mw=-e_1\) \emph{exactly}, since
\[
 \det M={U_y[1+(1+\Gamma\beta)h]\over1+\Gamma\beta h}.
\]
The three outer equalities are \((E_1)_x=1+h\),
\((C_v)_y=1+h\), \((J_z)_y-(J_z)_x=1+h\).
The segments \(E_1C_v\) and \(E_2J_z\) contain \((1,1)\) and
\(e_2\) respectively. The weights of \(E_1\) and \(J_z\) at these
incidences are
\[
 {h\over1+h-d},\qquad {\beta h\over\sigma+\beta h}.
\]
They are strictly between zero and one for small positive \(h\).
The two sides meeting the vertex \(-e_1\), and their opposites,
supply the other inner equalities.

Here is the complete leading-sign classification. Tests use
directed consecutive turns, consecutive radial determinants,
the six strip inequalities on each of the five image generators,
and the six hexagon vertices on each of ten directed sides.
\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
Tests & Positive constant & Positive \(h\)-term & Exact contact\\\midrule
Ten turns &4&6&0\\
Ten radial determinants &8&2&0\\
Thirty outer-strip tests &21&6&3\\
Sixty inner-side tests &32&20&8\\\bottomrule
\end{tabular}
\end{center}
The 99 nonzero leading coefficients are strictly positive elements
of \(\mathbb Q(r)\). The eleven zero rows are exactly the three
outer and eight inner incidences just identified, and vanish to
all orders. Their row identities and exact coefficients are listed
in the support; Appendix~\ref{app:signs} gives the underlying
first-order generators and exhaustive indexing. Analyticity and
this finite strict list give one common small positive interval.
Thus the polygon is a genuine decagon and
\(H\subset MK_h\subset(1+h)H\). Finite numerical samples are not
used to obtain that common interval.

\begin{theorem}[Exact metric and all optimal maps]\label{thm:metric}
For the analytic family just constructed, on one sufficiently
small positive interval,
\[
 \delta(K_h)=h,\qquad
 \{L:H\subset LK_h\subset(1+h)H\}=\{SM_h:SH=H\}.
\]
This theorem is independent of H1, H2, P1 and P2.
\end{theorem}
\begin{proof}
The analytic construction and the geometry above use only the
explicit coordinates and analytic equations, not their interpretation
as vertex-index minima. We have a feasible sandwich. For fixed
\(K_h\), maps in a bounded-factor sandwich have bounded norm and
inverse: use inscribed and circumscribed Euclidean disks for
\(K_h,H\). The distance infimum is consequently attained.

Suppose improving or distinct same-factor maps exist along
\(h_j\downarrow0\). Since \(K_{h_j}\to H\), every limiting map
preserves \(H\). After a subsequence and a full hexagon symmetry,
write the competing maps as \((I+\Delta_j)M_{h_j}\),
\(\Delta_j\to0\). Subtract the six \emph{exact finite} contacts
of this witness before dividing by \(\|\Delta_j\|\).
For the short side, first use the exact division by \(gh\)
in \eqref{eq:shortnormal}; the other five forms have nonsingular
normalizations. If \(\Delta_j\ne0\), their uniformly quadratic
errors divided by its norm vanish. A nonzero unit limit would
therefore satisfy \eqref{eq:homcone}.
That cone contains only zero, a contradiction. This covers
\(\|\Delta_j\|\ll h_j^k\) for every fixed \(k\); no comparison
between displacement and \(h_j\) was assumed. If \(\Delta_j=0\)
and the factor is smaller than \(1+h_j\), an exact outer contact
is violated. Compactness also rules out a smaller unattained
infimum. Therefore every optimal map is \(SM_h\).
Conversely all such maps are optimal by symmetry of \(H\).
\end{proof}

\subsection{The actual kink and the global indices}\label{sec:attainment}
At \(Z_*\), equations \eqref{eq:IFT} give
\(1=Z_*-C_h=Q_g(Z_*)\). Just to its left the active branch is
\(Q=1\). Just to its right the cap dominates, since its limiting
\(Z\)-slope is one while the gauge root's slope is \(\tau<1\).
The left and right clipped derivatives divided by \(h^2\) tend to
\(-1/2\) and \(T-1/2\). Both analytic branch second derivatives
converge uniformly to \(F_0''(Z)>0\) on a short fixed collar.
Consequently the junction is the unique scalar minimum there.
P2 supplies localization outside the collar and the lower comparison
for all nonradial actual enclosures inside it. Hence it is the
actual diagonal minimum, with \(Q=1\).

The exact equality \(C=W_d\) and
\(W_d-V_d=h^2/4+O(h^3)>0\) now give, by \eqref{eq:global},
\[
 V(K_h)=V_d,\qquad W(K_h)=W_d=C.
\]
The analytic branch, its actual kink value, and the separate
centered optimum are analytic in \(h\). The coefficients in
\eqref{eq:jets}--\eqref{eq:loss} therefore yield
\[
 W(K_h)-V(K_h)=h^2/4+c_*h^3+d_*h^4+O(h^5).
\]
This finishes the matching lower bound in
Theorem~\ref{thm:envelope} for every sufficiently small \(h\).
It also realizes the classified profile. The analytic fifth-order
remainder on this one family has not been transferred to all decagons.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The upper envelope and shape classification concern genuine
origin-symmetric planar decagons near the affine-regular hexagon,
with the untranslated linear distance. They leave an effective
cutoff, the fifth-order envelope, and finite-distance maximizing
bodies open. The metric uniqueness theorem concerns the displayed
sandwich maps, not uniqueness of extremal bodies. The analytic
family may exist beyond the interval of the index formula:
numerical tests at \(h=2^{-5},2^{-6}\) find that its displayed
junction is not yet the clipped minimum. No effective cutoff
is inferred from those finite tests.

\paragraph{Research standard, status and verification.}
The governing protocol is the author's own \emph{AI Assisted
Mathematical Research Public Release Standard} (AIM-R), version 2.6,
editorial edition 2 \cite{aimr}, with its organization and readability
companion \cite{guide}. The results remain provisional analytic
candidates. Written proofs supply the continuous arguments;
exact algebra and finite geometry support specified parts.
The index claims retain H1, H2, P1 and P2. The companion Verification
and Reproducibility Report identifies their scopes and the remaining
assurance obligations.

\paragraph{AI assistance and actual human assessment.}
The author directed the investigation and retains responsibility
for the presentation and corrections. Under that direction,
Codex developed the proof, code and manuscript. ChatGPT (OpenAI)
and Claude (Anthropic) provided adversarial review; ChatGPT also
provided a separate article-first exposition assessment.
The report identifies the exact scope and context of each review. Qualified human mathematical examination and formal proof
verification are undocumented; the extent of the author's technical
examination is not established by this record.

\paragraph{Tools and supporting material.}
Python exact arithmetic and high-precision numerical checks
supplement the analytic proof. The finite witness tests use decimal
arithmetic without interval certification. The matching support ZIP contains
the sources, exact claims, dependencies, checkers and reproduction
instructions. Its report is at
\path{report/PLANAR_DECAGON_QUARTIC_VERIFICATION_REPORT_V1_20261118.pdf}.
Finite checks do not certify the imported global minima or continuous
uniformity; detailed computational scope is recorded there.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0. Included third-party
materials retain their own terms. The author's corrections form is
\url{https://tally.so/r/XxVr7O}.

\appendix
\section{Exhaustive leading geometry}\label{app:signs}
The following first-order image data suffice to reconstruct all
110 rows in \S\ref{sec:geometry}. With
\(s_1=b_*+s_0-\tau\beta_*\), write each point as its displayed
constant and linear terms plus \(O(h^2)\):
\[
\begin{gathered}
 E_1=(1+h,Gh),\quad C_v=(1,1+h),\quad E_2=(\beta_*h,1+\beta_*h),\\
 J_z=(-s_0-s_1h,\tau+(1-s_1)h),\quad Mw=(-1,0).
\end{gathered}
\]
Index the ten image vertices \(P_i\), starting with these five,
then their negatives, and the six hexagon vertices
\(H_j=e_1,(1,1),e_2,-e_1,(-1,-1),-e_2\), with zero-based indices.
The ten turns are \(\det(P_i-P_{i-1},P_{i+1}-P_i)\), and the ten
radial tests are \(\det(P_i,P_{i+1})\). The 30 strip tests are
\(1+h\mp f(P_i)\), \(i<5\), \(f=x,y,y-x\). The 60 inner tests
are \(\det(P_{i+1}-P_i,H_j-P_i)\).

The exact zero strip rows are \((i,f,\text{sign})=(0,x,+),
(1,y,+),(3,y-x,+)\). The exact zero inner rows \((i,j)\) are
\[
 (0,1),(2,2),(3,3),(4,3),(5,4),(7,5),(8,0),(9,0).
\]
All other rows have positive constant or positive linear
coefficient as counted in the table. Expanding the two-by-two
determinants in the displayed data proves these signs in
\(\mathbb Q(\sqrt2)\); the complete exact row listing is retained
with the checker. The zero rows are exact by the finite incidences,
so no undecided higher-order zero is hidden in this enumeration.

\section{Origins of the scalar coefficients}\label{app:coeff}
For a short way to reproduce \eqref{eq:jets}, let \([h^j]\)
mean coefficient extraction after substituting the exact chart.
Take the reference rescaled controls
\((\gamma,\mu,\alpha,\chi,\epsilon,\xi)=(0,-\Lambda_W,0,0,0,0)\).
Solve \(F_Z(Z_e,1)=0\) successively in powers of \(h\), and then
solve \eqref{eq:gauge} for the root at this same \(Z_e\).
The constants have the following origins:
\begin{center}
\begin{tabular}{@{}cl@{}}\toprule
Constant & Coefficient at that reference chart\\\midrule
\(D_0\) & \([h^4](W_d-E_{\rm rel})\)\\
\(C_0\) & \([h^2](Z_e-C_h-1)\)\\
\(R_0\) & \([h^2](Q_g(Z_e)-1)\)\\
\(L_0\) & \([h^2](Z_e-T-z_1h)\)\\\bottomrule
\end{tabular}
\end{center}
Varying \(\mu\) gives the four respective slopes
\(K_1,s_0/2,r/2,G/2\) in \eqref{eq:jetconstants}.
The remaining control coefficients are the displayed affine terms
in \eqref{eq:jets}. Finally \(k_0=(1+6r)/8\) is the coefficient
remaining in the loss identity after the cap and gauge residuals
are separated. All these are finite rational expansions over
\(\mathbb Q(r)\); the support supplies their independent formal replay.

\end{document}